\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,fancyhdr,xcolor,microtype,graphicx}
\definecolor{deep}{HTML}{143354}
\definecolor{sea}{HTML}{006761}
\newcommand{\titleline}[1]{{\LARGE\color{deep}\bfseries #1\par}\medskip}
\newcommand{\lead}[1]{\textbf{\color{sea}#1.}\enspace}
\begin{document}
\titleline{The value of a second rescheduling opportunity in spectral testing}
{\large Atsuo Sadahiro}\par
{\small\color{sea}\sffamily MSC 2020: 62G10 \quad $\cdot$ \quad Conditional computer-assisted result}
\medskip

\lead{Abstract}A spectral test chooses when to sample a binary Fourier signal. It can change the measurement phase after each sign, but can revise the list of sampling times only between blocks. We ask whether allowing two revisions instead of one can strictly lower the cost required on every path. For a specified pair of composite hypotheses we construct three-block tests for every error target in $[0.099905,0.100010]$. Conditional on a weighted lower certificate for randomized two-block tests, the cost gap is at least $0.00024$ throughout this range. The comparison tolerates relative price changes of two parts per million and bounded conditional mean errors. A rational verifier checks the construction and its comparison with 147 supplied lower scores. A separate integer replay reconstructs the scores from a checked action grid. The argument relies on the validity of the lower recurrence and its implementation.

\bigskip
\titleline{1 \quad Why count revisions?}
The first few observations can change which measurement time is worth its price. A rule that commits to a long first list saves a revision but risks spending its budget on an unhelpful time. A short first list leaves more budget but less evidence for the next choice. To isolate the effect of scheduling we allow both competitors to change phase after every sign.

The distinction between two and three stages appears in asymptotic testing [1,2]. Finite adaptive gains also occur in classical channel discrimination [3], and property testing admits hierarchies of adaptive rounds [4]. Here a single spectral law links a continuum of actions. We constrain the two errors separately and charge the most expensive possible path. Results about asymptotic error exponents [5,6] leave this finite question open for the present model.

The earlier spectral example [7, Appendix C, Theorem 15] compares a two-block construction with repetition at one preselected time. Our lower bound must accommodate a heterogeneous list followed by another list chosen from its observations. We make no inference about the gap between unrestricted one-block and two-block schedules.
\newpage
\titleline{2 \quad Experiment and main result}
Fix a probability law $\mu$ on $[-1,1]$ satisfying one of two hypotheses,
\[
 A:\ \mu(|z|\le 1/6)\ge .99,\qquad B:\ \mu(|z|\ge 1/3)=1.
\]
At time $t\ge0$ and phase $\phi$, a sign $Y$ has conditional mean satisfying
\[
 \left|\mathrm{E}(Y\mid\text{history},t,\phi)
 -\int\cos(tz+\phi)\,d\mu(z)\right|\le b,\qquad
 |b-1/128|\le H=5.05\cdot10^{-8}.
\]
The response may depend on the law and history but cannot anticipate future private draws. The tolerance can vary by query. The price is deterministic, known and uninformative about the law. With $c_0(t)=\max(1,t)^4$ we allow
\[
 (1-\rho)c_0(t)\le c(t,\phi)\le(1+\rho)c_0(t),\qquad \rho=2\cdot10^{-6}.
\]
A block commits at entry to its length and ordered times. Empty blocks are allowed. Phases may adapt within a block. Stopping early ends the test. After a completed block the next list can depend on all earlier observations. A cap binds for every path and private seed. Let $C_s(e)$ be the infimum cap for at most $s$ blocks and both worst-case error probabilities at most $e$, with exact timing. The superscript $\mathrm{det}$ restricts the test to deterministic rules.

\lead{Theorem 1 (conditional on Lemma L)}For each $e\in I=[.099905,.100010]$ there exist a deterministic three-block test and a closed cap interval $[a_e,a_e+.00024]$. For every permitted price and tolerance, throughout this interval the test achieves both targets and every randomized two-block rule fails at least one. The construction also allows the timing deviations of Section 3. In particular,
\[
 \boxed{C_2(e)-C_3^{\rm det}(e)\ge .00024\qquad(e\in I).}
\]
\lead{Example}At $e=.1$, plan 4165 works throughout
\[
 [962.16873205,\ 962.16897205].
\]
The width is about $0.25$ parts per million of the cap. The significance is a strict ordering of the two costs. The interval and plan may change with the target.

\lead{Corollary 2 (under Lemma L)}For the same targets and timing family, the gap exceeds $.004088$ at nominal prices and $.00000888$ at relative price uncertainty $2.12\cdot10^{-6}$. Neither value represents an optimized threshold.
\newpage
\titleline{3 \quad Constructing the three-block test}
A hit is a negative sign at phase zero. A node uses $n$ repetitions at a specified time. In each of the first two blocks, the number of hits indexes a list of successors starting at zero. Missing entries decide $B$. A terminal node decides $B$ on at least $k$ hits. A zero-length terminal node with $k=0$ decides $B$ and one with $k=1$ decides $A$.

Each positive-length query centered at $t$ may take any time in $[t-2\cdot10^{-12},t+2\cdot10^{-12}]\cap[1,3]$. For terminal nodes with $10\le k\le n\le20$ extend the lower endpoint to $1$. This perturbation can differ from shot to shot.

\lead{One step}Write $c=1+1/128+H$. At actual time $v$ the hit probability under $A$ and the miss probability under $B$ are bounded above respectively by
\[
 p(v)=\tfrac12(c-.99\cos(v/6)-.01\cos v),\qquad
 q(v)=\tfrac12(c+\cos(v/3)).
\]
Indeed cosine decreases on $[0,3]$. Under $A$ at least $.99$ of the mass has cosine at least $\cos(v/6)$ and the rest at least $\cos v$. Under $B$ every cosine is at most $\cos(v/3)$. The largest $p$ occurs at the upper time and the largest $q$ at the lower time.

\lead{Propagation}For miss and hit child errors $x,y$ on the relevant side, the two parent bounds are
\[
 A:\ x+p(y-x)_+,\qquad B:\ y+q(x-y)_+.
\]
These maximize the conditional expectation over the allowed one-sided probability ranges. Start with errors $(0,1)$ for decision $A$ and $(1,0)$ for decision $B$. Backward induction bounds every admissible kernel without assuming independence. The path charge $P$ is the node cost at its upper time plus the largest child charge, recursively.

\lead{Plan 4165}The first list has 297 shots at $1.155511499208$. Zero hits lead to 188 shots at $1.214803549886$. If this second count is also zero the final list uses 20 shots at $1.038357345299$ with threshold 11. All branches together give $P<962.166807711$ and both errors below $.099999961400$.
\newpage
\titleline{4 \quad A lower certificate for two blocks}
\lead{Lemma L (computational premise)} For nominal budget $x\in[962,963)$ set $48x=k+\beta$, $D=2^{31}$, $g=12500933/12500000$, $d=29$. Write $[f]_i$ for $(1-\beta)f_{ki}+\beta f_{k+1,i}$ and $w^\sigma_{ki}=g^{\sigma(di-k)}$. With root scores $V$ from \texttt{roots37.csv}, any two-block test of nominal cap $x$ has errors $a,b$ that on a single pair of admissible response laws satisfy, simultaneously for $i=1565,1566,1567$,
\[
 [w^+]_i\,a+[w^-]_i\,b\ \ge\ [V]_i/D .
\]
The signs $+$ and $-$ denote $\sigma=1$ and $-1$. Locally $b$ denotes the second error. Appendices A--C describe the computational evidence for this lemma. The index can depend on the cap, never on the private seed.

\lead{Fixed adversaries}Take symmetric laws with magnitude distributions $.99\delta_{1/6}+.01\delta_1$ and $\delta_{1/3}$. Their zero-phase means are $A=.99\cos(t/6)+.01\cos t$ and $B=\cos(t/3)$. The cap gives $t<5.6$. Here $1-A\le3t^2/160$ and $1-B\ge2t^2/(9\pi^2)$ by the sine chord bound, so $A\ge B$. Put $b_*=1/128-5.05\cdot10^{-8}$, $s=\min(b_*,(A-B)/2)$. Use independent fresh signs of means $A-s,B+s$, respectively, multiplied by a fresh sign of mean $\cos\phi$. This defines the two kernels for all histories and respects every permitted tolerance. When the means agree a common coin suffices. Otherwise the negative probabilities before phase adjustment are
\[
 p=(1+b_*-A)/2,\qquad q=(1-b_*-B)/2 .
\]

\lead{Simulation and order}A source hit $X$ with probabilities $u<v$ simulates $p<q$ by outputting a hit with conditional probability $p+(q-p)(X-u)/(v-u)$ whenever both endpoints are in $[0,1]$. Reduction to $[1,3]$ is outlined in Section 5. For each committed list, charge its longest reachable prefix. Shorter prefixes can be padded by ignored observations since stopping terminates the test. After converting to nominal cost the prefix fits the cap, since a path realizes it and the times are fixed. First obtain the independent source bits in any fixed order within that list, then restore their original order and simulate the phases and decisions. No query crosses the list boundary.

\lead{Private coins}For unaffordable times use the ideal means. The pair of kernels is fixed before drawing the seed. A bound on the larger error for each seed would be insufficient. For example, mixing $(.18,0)$ and $(0,.18)$ equally yields $(.09,.09)$. Instead, average the same weighted inequality over private tapes at a fixed cap and column, and only then divide by the sum of weights and maximize over columns.
\newpage
\titleline{5 \quad How the lower scores are formed}
Sections 5 and 6 justify the interpolation used in the lower recurrence. The score table is a premise of Theorem 1. The steps below specify how continuous actions and changes of order enter its audit.

\lead{Short and long times}Write $h=2.525\cdot10^{-8}$. For informative $0<t\le1$ use $1-\cos z\ge11z^2/24$ on $[0,1]$ and $\sin z\ge z-z^3/6$ to obtain
\[
 p\ge1/256-h+11t^2/1280,\quad p<.02,\quad q\le t^2/36+h,
 \quad p'/t\le3/160,\quad q'/t\ge53/972 .
\]
The lower bound for $(q'p-qp')/t$ is affine in $t^2$ and positive at both ends. Also $.98(53/972)>3/160$. Hence both $q/p$ and $(1-p)/(1-q)$ increase on the informative range. The time-one bit can simulate the target at equal price. A common output covers the remaining times.

For each $j=15,\ldots,27$ use $n$ time-$6/5$ bits and report a hit above $k$ hits, accepting ties with probability $r/100$. The rows of \texttt{long.json} specify $(j,n,k,r)$ and two downward margins scaled by $10^{15}$. The price is at most $(j/5)^4$. Exact binomial tails with directed cosine bounds give $u<p(j/5)$ and $v>q((j+1)/5)$ by more than $.00178$. Both targets increase there since $.0825\sin(t/6)>.005$ and $\sin(t/3)>0$. This proves simulation throughout each interval.

\lead{Stored operators}A label groups times by cost. A tap is a nonnegative coefficient on a shifted child score. For a fine cell $48t^4=m+\alpha$, write $c_{zms}$ for the stored nonnegative tap divided by $D$, at outcome $z$ and column shift $s$. Put $r=g^{-\sigma}$, $F_r(y)=1-y+ry$, and
\[
 L_m=\sum_s c_{zms}g^{\sigma(m+ds)},\quad
 U_{\sigma z}=F_{1/r}(\alpha)((1-\alpha)L_m+\alpha rL_{m+1}).
\]
Indeed, for child budget $k+\beta-m-\alpha$ the first factor is a ceiling on the exact ratio. Its numerator is $F_{1/r}(\alpha-\beta)$ if $\beta\le\alpha$, otherwise $F_r(\beta-\alpha)$, with denominator $F_r(\beta)$. The extrema on each piece occur at endpoints and $F_r(\alpha)F_{1/r}(\alpha)\ge1$. Coarse cells charge the integer left tick and use $L_m$ alone.

Take $u=U_{+1}$ and $v=1-U_{-0}$. The two row sums are at most one. Thus the source probabilities dominate all taps in the weighted child bound. The checks $0<p<q<1$, $v>u$, $pv\ge qu$ and $(1-q)(1-u)\ge(1-p)(1-v)$ prove simulation. After each source outcome use the same conditional continuation for every tap.
\newpage
\titleline{6 \quad Interpolation and list order}
\lead{State variable}A table entry lower bounds the minimum weighted sum of the two errors, scaled by $D$, for a remaining budget and a specified class of lists. Stopping costs the smaller of the two weights before scaling. First-list outcomes may change the second list. Within a committed list the remaining times must stay fixed.

\lead{Two fractions}Let $T_m$ sum the outcome taps on a child table $Y$ valid from tick $L$. At parent tick $k$ put
\[
 A_k=T_mY_{k-m},\quad B_k=T_{m+1}Y_{k-m-1},\quad
 C_k=T_mY_{k-m-1}+T_{m+1}Y_{k-m}.
\]
At an integer budget the mixed action on the actual interpolated child gives $(1-\alpha)^2 A_k+\alpha(1-\alpha)C_k+\alpha^2 B_k$. The minimum of $A_k,C_k/2,B_k$ is safe, as is the exact quadratic minimum rounded down. At $\beta=\alpha$ the expression equals $(1-\alpha)A_k+\alpha B_{k+1}$. It is affine in $\beta$ on either side, proving the interpolated lower bound by endpoint tests. At $k=L+m$ only $\beta\ge\alpha$ is feasible and $A_k$ suffices. This handles a newly available class without rounding its child budget down.

\lead{Columns and orders}The stored columns are $\lfloor k/29\rfloor+j$, $|j|\le1664$. At an origin shift clip each unmatched entry to at most $g^{-29}$ times its inner neighbor. Extend further by $g^{-29h}$ at distance $h$, rounding down. At the nearest common column both true weights transform by at least that factor, so interpolation remains valid for nonnegative errors. For alternative extraction orders, retain an order covering both endpoint scores before clipping. Choosing the larger previous order and breaking ties at the current endpoint does this. For the sharpened mask rule the old and new admissible masks must intersect. Taking independent endpoint maxima would not justify interpolation.

\lead{Induction}A repeated label is either absent or can be placed first, reducing the budget by at least 48 ticks. A list containing both extreme labels admits either extraction, leaving the opposite extreme required. This proves the interval recursions by induction on budget and then label span. For the first list choose a closed band containing its actual remaining balance. The terminal table applies on the band, and the empty-list transition is unavailable above it. At an integer band edge the applicable endpoint remains included. Taking minima over bands at the two ticks can only lower the interpolated bound.

\lead{Mixtures}Every fixed first list is central, contains an outside fine label, or contains a coarse label. Move the designated occurrence first where needed. Take the minimum of the three lower bounds at both ticks for the same absolute column. Condition on the law-independent private seed, apply the inequality in Section 4 and integrate. Only then take the best column. This proves the asserted mixture step even when different seeds use different bands or list classes.
\newpage
\titleline{7 \quad Proof of Theorem 1}
The certificate consists of 1,881 rows $(j,l,h,a,b,i)$ after rescaling. Here $j$ selects a plan, $[l,h]$ is its target interval, $[a,b]$ its cap interval and $i$ an absolute column. Let $L$ be the larger error bound from Section 3. Put $\eta=10^{-12}$ and $S=w^++w^-$. The verifier checks
\begin{align*}
 L &\le l-\eta, & (1+\rho)P &\le a, & b-a&=.00024,\\
 x&=b/(1-\rho), &962&\le x<963, &
 [V]_i-4&>D(h+\eta)[S]_i .
\end{align*}
Interpolation uses $48x$ and acts separately on the scores and weights. The subtraction of four raw integer units weakens the comparison and provides a check on sensitivity.

Fix $e\in[l,h]$. The first two inequalities certify the plan even at cap $a$. A test at any cap at most $b$ has nominal cost at most $x$ on every path. By Lemma L its larger error on the fixed pair is at least $[V]_i/(D[S]_i)>h$. Thus no two-block rule at that cap meets both targets. The first row starts at $.099905$, each right endpoint equals the next left endpoint, and the last row ends at $.100010$. Either row works at a shared endpoint. Hence $C_3^{\rm det}(e)\le a$ and $C_2(e)\ge b$. The latter is weak because an infimum need not be attained. \hfill$\rule{6pt}{6pt}$

\lead{Arithmetic}The verifier stores times as integers in units of $10^{-12}$ and sums costs in units of $10^{-48}$. It evaluates Taylor polynomials for cosine exactly. On $[0,3]$ the alternating tail has decreasing magnitudes after degree 40, so degrees 40 and 42 give upper and lower bounds. It rounds the cosine bounds outward and the error recursion upward on the grid $2^{-104}$. The final lower comparison uses exact rational powers.

\lead{Example row}For plan 4165 the verifier uses column 1566 and ticks 46184 and 46185. Its target interval is $[.099999961401,.100000016421]$. Even after raising the upper comparison target by $\eta$ and lowering both root scores by four units the inequality remains strict.

\lead{Proof of Corollary 2}Set $A_0=a/(1+\rho)$ and $B_0=b/(1-\rho)$. The table gives $962<A_0<B_0<963$ in every row. At uncertainty $s$ the same two comparisons certify the interval $[(1+s)A_0,(1-s)B_0]$. Its width is
\[
 .00024+(\rho-s)(A_0+B_0).
\]
Use $A_0+B_0>1924$ at $s=0$ and $A_0+B_0<1926$ at $s=2.12\cdot10^{-6}$. Both bounds are uniform over the finite table. \hfill\rule{6pt}{6pt}
\newpage
\titleline{A \quad From continuous time to a grid}
\lead{Units and labels}A tick is $1/48$ of nominal cost. A fine label $m$ covers $48t^4\in[m,m+1]$ for $48\le m<288$. The 58 coarse labels partition $[288,3888]$ at the subsequent stored left endpoints and the final right endpoint. Use either valid representation on a shared boundary. Coarse actions are charged at their left endpoint, giving the continuation additional budget. The extra fine row at 288 supplies a right endpoint only.

\lead{Why the coefficients suffice}For sign $\sigma$ and source outcome $z$, the weighted sum of the shifted child weights divided by the parent weight is bounded by $U_{\sigma z}$ in Section 5. Here $\sigma=+$ corresponds to $A$, and $z=1$ denotes a hit. The two row inequalities imply
\[
 U_{+0}\le1-u,\quad U_{+1}=u,\quad
 U_{-0}=1-v,\quad U_{-1}\le v.
\]
Thus, for each hypothesis and each outcome, the probability of that outcome pays for all the associated nonnegative terms in the continuation bound. Apply this inequality to the conditional error after the source outcome, averaging any extra randomization used to simulate the target observation. Every shift uses that same continuation. Summing over outcomes proves the one-action inequality before rounding.

\lead{Whole cells}For an interval of times enclosed by dyadic endpoints $l/2^{72}$ and $r/2^{72}$, substitute
\[
 t=\frac{l+ry}{2^{72}(1+y)},\qquad y\ge0.
\]
The degree 32 and 34 cosine polynomials bracket the true cosine. Round each exponential load upward on a $2^{-152}$ grid. The coefficients multiplying those loads are nonnegative on the actual cell. Clear positive denominators and test positive coefficients of the resulting polynomials, including the leading terms at infinity. This checks both row inequalities, $v>u$, $0<p<q<1$, and the two simulation inequalities over the full cell. The program also checks the stopping values $\lfloor Dg^{-|29i-k|}\rfloor$ by bracketing consecutive powers using integer division.

\lead{Stopping}A fixed decision pays one of the two weights. A mixture pays at least their minimum. A chord joining lower stopping values stays below both linearly interpolated weights, even where the smaller weight changes.
\newpage
\titleline{B \quad Reconstructing the terminal list}
\lead{Normalized update}For a fine action let $A,B,C$ be the diagonal and cross terms of Section 6 with the common denominator $D$ removed from the taps and with integer child scores. The two versions of the update divide by $D$ and round down. The basic version takes $\min(A,B,C/2)$. The refined version uses the exact minimum over $0\le t\le1$ of
\[
 A(1-t)^2+Ct(1-t)+Bt^2.
\]
Writing $M=\min(A,B)$, this minimum is $M$ if $C\ge2M$. Otherwise it is
\[
 M-\frac{(2M-C)^2}{4(A+B-C)} .
\]
The latter follows by completing the square. The new implementation rounds the subtracted fraction up before integer division. When only the left endpoint is available it uses $A$. A coarse label uses a single dot product.

\lead{Fixed lists}For each label interval $[a,b]\subseteq[81,90]$ maintain a score allowing any fixed terminal list in that interval. At a singleton compare stopping with taking the label once and recurring. For $a<b$ a list either omits an extreme or admits both extraction orders. Compare the two shorter intervals with extraction of $a$ and of $b$ from the full interval. Write $x,y$ for the resulting bounds after minimizing each with the two omission scores.

\lead{One order across each cell}For the basic table, prefer the order giving the higher score at the preceding tick and break ties at the current tick. This retains a common order supporting both endpoint bounds. For the refined table keep a set $F$ of orders supporting the preceding score. Take the smaller of the best current score allowed by $F$ and the current score supported by the basic table's preferred order, requiring both on a basic tie. Replace $F$ by all orders supporting this new value. The intersection with the previous set is nonempty. This construction can sacrifice a pointwise improvement to justify the entire interpolated segment.

\lead{Remaining labels}Starting from the central interval, add each remaining label in turn, taking the minimum of omitting it and extracting it once with repetitions allowed. Use increasing distance of the left tick from 86, breaking ties in file order. This gives tables through tick 46224 (basic) and 18672 (refined).
\newpage
\titleline{C \quad Reconstructing the first list}
\lead{Central class}A central first list contains only fine labels 74 through 99. Group lists by the nominal balance left for the terminal list. In a band $[l,h]$ the no-action transition uses the terminal score for a balance in the band. Above $h$ use the stopping ceiling in place of an unavailable transition. A list ending below $l$ is infeasible. Bands include their endpoints.

For $[a,b]\subseteq[82,89]$ maintain two tables requiring the presence of the left or right extreme. At a singleton compute a required occurrence by extracting once from the table allowing zero or more. For a longer interval, a list requiring $a$ either omits $b$ or contains both. The latter allows extracting $a$ and leaving $b$ required, or extracting $b$ and leaving $a$ required. Apply the common-order rule before minimizing with the omission alternative. Exchange left and right for the second table. Take the minimum over the possible maxima and the empty list. Add the other 18 labels as in Appendix B, this time ordering by distance from 87.

\lead{Three exhaustive cases}The central calculation uses 80 bands, with the refined terminal table below balance 374 and the basic table above. To handle a first list with an outside fine label, a separate calculation uses 51 wider bands, switching terminal tables at 359. It joins the central scores by taking minima and adds the 214 outside labels in order of distance from $88.5$, with ties resolved by increasing label. Move an outside occurrence first and use the resulting table for the continuation. The 51-band calculation never substitutes for the 80-band central comparison.

A first list containing a coarse label can move it first. After this required action allow a fresh adaptive choice after every outcome. This relaxation supplies the third lower bound. No comparison between different seeds or hypotheses is needed to select a first action.

\lead{Projection}For each of the 147 tick-column pairs take the smallest central score. At that same index the best outside and coarse lower bounds exceed it by at least 916 and 209716 integer units, respectively. The outside test checks $214\times147$ action minima against 5654 distinct continuation entries. Four ties at column 1567 occur at ticks 46207, 46209, 46217 and 46219. In each case bands starting at 351 and 354 give the same score.
\newpage
\titleline{D \quad Evidence and limitations}
\lead{Scope of the audit}We reimplemented the two terminal tables and the first-list recursions with direct products. The 80 central bands give 3920 matching row summaries. The separate 51-band calculation and its extension agree with the stored array digests. The coarse computation uses the previous direct verifier. The two implementations share the action grid and the mathematical recurrences. Agreement checks reproducibility. It cannot exclude a common error in the model, reduction or proof.

\lead{Catalogue sensitivity}For a plan of nominal charge $P$ test the upper cap $(1+\rho)P+w$ directly, before decimal rounding. The archive records the largest uniform integer debit to the 147 scores that still covers $I$ under this rule using the same 1,881 labels.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Width $w$ & .000248 & .000245 & .000240 & .000230\\
\midrule
Maximum debit & 0 & 1 & 4 & 9\\
\bottomrule
\end{tabular}
\end{center}
A wider archived interval of length $.0002482793284137628241$ has a certified overlap margin near $10^{-26}$ at the switch from plan 4962 to 1254. At width $.0002$ the smallest cover under the archived rule uses 1,380 of 8,603 labels. These comparisons are specific to the catalogue and do not bound the best possible three-block design.

\lead{Reproduction}In \texttt{anc/}, run \texttt{python3 -IB verify.py} for all 1,881 rows or add \texttt{--example} for plan 4165. Run \texttt{project.py} to reconstruct the 147 scores from saved summaries. The scripts \texttt{inspect\_grid.py}, \texttt{continuum.py} and \texttt{reduction.py} check the grid and time reductions. The C++ array generators and the historical catalogue search are outside this deposit.

{\large\bfseries\color{deep}References}\par
\small\setlength{\parskip}{3pt}
\hangindent=18pt [1] G. Lorden. Asymptotic efficiency of three-stage hypothesis tests. Annals of Statistics (1983). doi:10.1214/aos/1176346064.\par
\hangindent=18pt [2] Y. Xing and G. Fellouris. Asymptotically optimal multistage tests for non-iid data. Statistica Sinica 34 (2024), 2325–2346. doi:10.5705/ss.202022.0235.\par
\hangindent=18pt [3] A. W. Harrow, A. Hassidim, D. W. Leung and J. Watrous. Adaptive versus non-adaptive strategies for quantum channel discrimination. arXiv:0909.0256.\par
\hangindent=18pt [4] C. Canonne and T. Gur. An adaptivity hierarchy theorem for property testing. arXiv:1702.05678.\par
\hangindent=18pt [5] M. Hayashi. Discrimination of two channels by adaptive methods and its application to quantum system. doi:10.1109/TIT.2009.2023726.\par
\hangindent=18pt [6] S. Nitinawarat, G. Atia and V. V. Veeravalli. Controlled sensing for multihypothesis testing. arXiv:1205.0858.\par
\hangindent=18pt [7] A. Sadahiro. Bias thresholds and the cost of spectral certification near a geometric transition. Hexagon 2612.03087v1.\par
\end{document}